\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}

\newcommand{\Ot}{\tilde O}

\title{A Quadratic Lower Bound for Additive Spanners\\ of Hierarchical Graphs}
\hypersetup{pdftitle={A Quadratic Lower Bound for Additive Spanners of Hierarchical Graphs},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A hierarchical graph is a vertex set with disjoint edge sets $E_1,\dots,E_L$, and its graph at level $\ell$ has the edges $E_1\cup\dots\cup E_\ell$. A hierarchical $\beta$-additive spanner is an edge set that, restricted to each level, preserves all distances of that level up to an additive error $\beta$. For graphs with $n$ vertices we prove the following.
\begin{itemize}
\item Some hierarchical graphs force $\Omega(n^2)$ edges in every spanner with $\beta<4$.
\item For depth $L\le n$, the worst-case size of a hierarchical $2$-additive spanner is $\Theta(n^{3/2}\sqrt L)$, and the lower bound holds for every $\beta<4$.
\item Some hierarchical graphs force $\Omega(n^{8/5})$ edges in every spanner with $\beta<6$.
\item For every constant $k\ge2$, every hierarchical graph has a hierarchical $4k$-additive spanner with $O(n^{1+(k+1)/(2k+1)}\log n)$ edges.
\end{itemize}
\end{abstract}

\section{Introduction}

A \emph{hierarchical graph} of depth $L$ is a vertex set $V$ with $n$ vertices and disjoint edge sets $E_1,\dots,E_L$. The graph at level $\ell$ is $G_\ell=(V,E_1\cup\dots\cup E_\ell)$. All graphs are undirected and unweighted. We write $d(u,v,F)$ for the distance of $u$ and $v$ in a graph or edge set $F$. For a set $H\subseteq E_1\cup\dots\cup E_L$ let $H_\ell=H\cap G_\ell$. The set $H$ is an (all-pairs) \emph{hierarchical $\beta$-additive spanner} if
\[d(u,v,H_\ell)\le d(u,v,G_\ell)+\beta\qquad\text{for all $u,v$ and every $\ell$.}\]
Its size is the number of edges $\abs H$. The \emph{error} of a pair at level $\ell$ is $d(u,v,H_\ell)-d(u,v,G_\ell)$. Distances between unconnected vertices are infinite, and such pairs impose no condition. If the condition is only required for the pairs in a set $P$, then $H$ is a spanner \emph{for the pairs} $P$, and a \emph{hierarchical preserver} for $P$ is such a spanner with $\beta=0$. The notation $\Ot$ hides factors polylogarithmic in $n$.

Hierarchical spanners were studied in~\cite{hs}. There the graph $G_L$ is connected. This is no restriction here: a further level with edges that join the components changes no earlier level. Finding a lower bound $\Omega(n^{3/2+\epsilon})$ for some constant $\epsilon>0$ and $\beta=2$ is stated as an open problem in~\cite{hs}. Theorem~\ref{thm:quad} gives $\Omega(n^2)$. Without a hierarchy, error $2$ is possible with $O(n^{3/2})$ edges~\cite{acim,knudsen}.

\subsection*{Results}

\begin{theorem}\label{thm:quad}
For every $n\ge6$ there is a hierarchical graph with $n$ vertices in which every hierarchical $\beta$-additive spanner with $\beta<4$ has at least $\floor{(n+2)/8}^2=n^2/64-O(n)$ edges.
\end{theorem}

\begin{theorem}[depth]\label{thm:depth}
Let $1\le L\le n$. Every hierarchical graph with $n$ vertices and depth $L$ has a hierarchical $2$-additive spanner with $O(n^{3/2}\sqrt L)$ edges. There are hierarchical graphs with $\Theta(n)$ vertices and depth $L$ in which every hierarchical $\beta$-additive spanner with $\beta<4$ has $\Omega(n^{3/2}\sqrt L)$ edges.
\end{theorem}

\begin{theorem}\label{thm:six}
There are $n$-vertex hierarchical graphs in which every hierarchical $\beta$-additive spanner with $\beta<6$ has $\Omega(n^{8/5})$ edges.
\end{theorem}

\begin{theorem}\label{thm:upper}
Let $k\ge2$ be a constant. Every $n$-vertex hierarchical graph has a hierarchical $4k$-additive spanner with $O(n^{1+(k+1)/(2k+1)}\log n)$ edges.
\end{theorem}

Table~\ref{tab} compares these bounds with the previous ones, to our knowledge the best. The size drops from $\Theta(n^2)$ to $\Ot(n^{5/3})$ when the allowed error reaches $4$, and for large constant error the exponent comes arbitrarily close to the lower bound $3/2$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}>{\raggedright\arraybackslash}p{0.36\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Error $\beta$ & Previous best lower bound & Previous best upper bound & This paper\\
\midrule
$2\le\beta<4$ & $\Omega(n^{3/2})$ \cite{hs} & $O(n^2)$, trivial; at depth $L$ also $O(Ln^{3/2})$, one spanner per level, and $O(n^{5/3}L^{1/3})$, implied by \cite{hs} & $\Theta(n^2)$; $\Theta(n^{3/2}\sqrt L)$ for depth $L\le n$\\
\addlinespace
$4\le\beta<6$ & $\Omega(n^{3/2})$ \cite{hs} & $O(n^{5/3}\log^{1/3}n)$ \cite{hs} & $\Omega(n^{8/5})$\\
$\beta=8$ & $\Omega(n^{3/2})$ \cite{hs} & $O(n^{5/3}\log^{1/3}n)$ \cite{hs} & $O(n^{8/5}\log n)$\\
$\beta=12$ & $\Omega(n^{3/2})$ \cite{hs} & $O(n^{5/3}\log^{1/3}n)$ \cite{hs} & $O(n^{11/7}\log n)$\\
$\beta=4k$, constant $k\ge2$ & $\Omega(n^{3/2})$ \cite{hs} & $O(n^{5/3}\log^{1/3}n)$ \cite{hs} & exponent $1+\frac{k+1}{2k+1}$, which tends to $3/2$\\
\bottomrule
\end{tabular}
\caption{Size of hierarchical additive spanners of $n$-vertex graphs.}\label{tab}
\end{table}

\section{The quadratic lower bound}\label{sec:quad}

We prove Theorem~\ref{thm:quad}. Let $M,L\ge1$ and $N=4(L-1)+1$. The vertices are $A=\{a_1,\dots,a_M\}$, $B=\{b_1,\dots,b_L\}$, $C=\{c_1,\dots,c_L\}$, $D=\{d_1,\dots,d_M\}$ and a path $p_0,\dots,p_N$. Put $x_\ell=2(\ell-1)$ and $y_\ell=N-2(\ell-1)$, so $x_\ell<y_\ell$. Level $1$ has all edges $A\times B$ and $C\times D$, the path, and the edges $b_1p_{x_1}$, $c_1p_{y_1}$. Level $\ell\ge2$ has the two edges $b_\ell p_{x_\ell}$ and $c_\ell p_{y_\ell}$. The graph has $2M+6L-2$ vertices.

\begin{lemma}\label{lem:quad}
If $H$ is hierarchical $\beta$-additive with $\beta<4$, then for every $\ell$ it contains all $M$ edges $A\times\{b_\ell\}$ or all $M$ edges $\{c_\ell\}\times D$.
\end{lemma}

\begin{proof}
In $G_\ell$ the attached path vertices are $p_{x_j},p_{y_j}$ with $j\le\ell$. The path vertices strictly between $p_{x_\ell}$ and $p_{y_\ell}$ have degree $2$, and there is no other connection between the two sides. So for every subgraph $F$ of $G_\ell$, $a\in A$ and $d'\in D$,
\[d(a,d',F)\ge d(a,p_{x_\ell},F)+(y_\ell-x_\ell)+d(p_{y_\ell},d',F),\]
with equality for $F=G_\ell$. In $G_\ell$ both outer terms are $2$. Suppose that $ab_\ell\notin H$. A path of length $2$ from $a$ to $p_{x_\ell}$ would have $b_\ell$ as its middle vertex, since $b_\ell$ is the only vertex of $B$ adjacent to $p_{x_\ell}$. The subgraph of $G_\ell$ induced on $A\cup B\cup\{p_0,\dots,p_{x_\ell}\}$ is bipartite, with $a$ and $p_{x_\ell}$ on the same side: colour $A$ with $0$, $B$ with $1$ and $p_i$ with $i\bmod 2$. So $d(a,p_{x_\ell},H_\ell)$ is even and at least $4$. By symmetry $d(p_{y_\ell},d',H_\ell)\ge4$ if $c_\ell d'\notin H$. If both edges were missing for some $a$ and $d'$, the error of $(a,d')$ at level $\ell$ would be at least $4$. So one of the two edges is in $H$ for all $a$ and $d'$, which gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:quad}]
The sets of $M$ edges in Lemma~\ref{lem:quad} are disjoint for different levels, so $\abs H\ge ML$. For $n\ge6$ take $M=L=\floor{(n+2)/8}$ and attach the remaining $n-8M+2$ vertices as leaves at $p_0$ in level $1$.
\end{proof}

The value $4$ is sharp for this graph. Let $H$ consist of the path, all its attachments (including the leaves) and a spanning double star of each of $A\times B$ and $C\times D$, which has $O(M+L)$ edges in total. The double star of $A\times B$ consists of the edges $a_1b$ with $b\in B$ and $ab_1$ with $a\in A$. It preserves the distance $2$ within $A$ and within $B$, and joins every $a$ to every $b$ by a path of length at most $3$. The same holds for $C\times D$. A piece of a shortest path inside $A\cup B$ that contains no end of the path joins two vertices of $B$, since the rest of the graph is reached only through $B$. So a shortest path of $G_\ell$ can be rerouted in $H_\ell$ with additional length at most $2$ at each of its two ends, and the error is at most $4$.

\section{Dependence on the depth}\label{sec:depth}

We prove Theorem~\ref{thm:depth}.

\paragraph{Upper bound.} The clustering of \cite[Section~5]{hs} with an integer parameter $\Delta$ has a set $S$ of at most $n/\Delta$ cluster centres \cite[Lemma~7]{hs}. By \cite[Theorem~11]{hs}, a hierarchical preserver of size $f$ for the pairs $S\times V$ gives a hierarchical $2$-additive spanner of size $O(f+n\Delta+n^2/\Delta)$. For every $s\in S$ and every $\ell$ take a breadth-first search tree of $G_\ell$ from $s$, so $f\le(n/\Delta)\cdot n\cdot L$. With $\Delta=\ceil{\sqrt{nL}}$ the size is $O(n^{3/2}\sqrt L)$.

\paragraph{Lower bound.} We arrange copies of a longer link in a square. Let $p,M\ge1$. For every row $r\in\{1,\dots,p\}$ there is a set $A_r$ and for every column $c\in\{1,\dots,p\}$ a set $D_c$, each of size $M$. Every pair $(r,c)$ has vertices $b_{rc}^\ell$ and $c_{rc}^\ell$ for $\ell\le L$ and a path $P_{rc}$ with $4(2L-1)$ edges. Its points $p_{rc}^\ell$ and $q_{rc}^\ell$ have distance $4(\ell-1)$ from its first and last vertex, respectively. Level $1$ has the paths, all edges between $A_r$ and the vertices $b_{rc}^\ell$ (all $c$ and $\ell$), and all edges between the vertices $c_{rc}^\ell$ (all $r$ and $\ell$) and $D_c$. Level $\ell$ also gets the edges $b_{rc}^\ell p_{rc}^\ell$ and $q_{rc}^\ell c_{rc}^\ell$, for every $(r,c)$; this includes $\ell=1$.

The set $A_r$ with its vertices $b_{rc}^\ell$ is called row component $r$, and $D_c$ with its vertices $c_{rc}^\ell$ is column component $c$. A row component $r$ and a column component $c$ are joined only by $P_{rc}$. Fix $\ell,r,c$, $a\in A_r$ and $d'\in D_c$, and let $\lambda=4(2(L-\ell)+1)$ be the distance of $p_{rc}^\ell$ and $q_{rc}^\ell$ on the path. Then $d(a,d',G_\ell)\le\lambda+4$. Suppose that $ab_{rc}^\ell$ and $c_{rc}^\ell d'$ are both missing in $H$. Consider a walk from $a$ to $d'$ in $H_\ell$ and its crossings from one component to another.
\begin{itemize}
\item \emph{One crossing.} It uses $P_{rc}$ between $b_{rc}^i$ and $c_{rc}^j$ with $i,j\le\ell$ and has length at least $2+\lambda+4(\ell-i)+4(\ell-j)$. At least one edge comes before it and one after it. If $(i,j)\ne(\ell,\ell)$, the walk therefore has length at least $\lambda+8$. If $i=j=\ell$, then the walk needs at least $3$ edges from $a$ to $b_{rc}^\ell$: the edge $ab_{rc}^\ell$ is missing, all neighbours of $a$ are vertices $b$ of row $r$, and none of them is adjacent to $b_{rc}^\ell$. The same holds at $d'$, so the length is at least $\lambda+8$.
\item \emph{More crossings.} The components and paths form a bipartite graph, so the number of crossings is odd and at least $3$. Each crossing has length at least $\lambda+2$, and the first and last edge of the walk are extra. The length is at least $3\lambda+8\ge\lambda+8$.
\end{itemize}
So the error is at least $4$. Hence for every $(r,c,\ell)$ a spanner $H$ with $\beta<4$ contains the $M$ edges from $A_r$ to $b_{rc}^\ell$ or the $M$ edges from $c_{rc}^\ell$ to $D_c$, and $\abs H\ge p^2LM$. The graph has $2pM+p^2(2L+4(2L-1)+1)$ vertices. With $p=\floor{\sqrt{n/L}}$ and $M=\floor{n/p}$ this is $\Theta(n)$, and $\abs H=\Omega(n^{3/2}\sqrt L)$.\qed

\section{Error below six}\label{sec:six}

We prove Theorem~\ref{thm:six}. Let $g,h,T,F\ge1$ be integers.

\paragraph{Middle part.} It has layers $0,\dots,h$, each a copy of $\{0,\dots,W-1\}$ with $W=g^2+hT$. We write $(k,z)$ for the vertex $z$ of layer $k$.

\paragraph{Gadgets.} Source gadget $i\in\{0,\dots,g-1\}$ has a set $A_i$ of $F$ vertices, centres $c_i^1,\dots,c_i^T$ and a path with the positions $2,3,\dots,4T-1$. Put $P_t=2t$ and $Q_t=4T+1-2t$, so $P_t\le2T<Q_t$. Target gadget $j\in\{0,\dots,g-1\}$ is a disjoint copy with a set $D_j$ and centres $e_j^1,\dots,e_j^T$.

\paragraph{Levels.} Level $1$ has the paths of all gadgets. Then come the phases $t=1,\dots,T$. Phase $t$ starts with one level that joins each centre $c_i^t$ to position $P_t$ of its path and to all of $A_i$, and each centre $e_j^t$ to position $P_t$ of its path and to all of $D_j$. Then it has $g^2$ levels $(t,i,j)$, in lexicographic order of $(i,j)$. With $b(i,j)=g(g-1-i)+j$, level $(t,i,j)$ has
\begin{itemize}
\item the \emph{line} $\Lambda(t,i,j)$ with the vertices $(k,b(i,j)+kt)$, $k=0,\dots,h$, that is, $h$ edges of \emph{slope} $t$,
\item the edges from position $Q_t$ of source gadget $i$ to $(0,b(i,j))$ and from position $Q_t$ of target gadget $j$ to $(h,b(i,j)+ht)$.
\end{itemize}
The map $b$ is a bijection onto $\{0,\dots,g^2-1\}$, so the lines fit into the layers. Lines of one phase are parallel and vertex-disjoint, and lines of different phases have different slopes. So all lines are edge-disjoint. The attachment edges are distinct as well.

We record four properties.

\paragraph{(a) Parity.} The graph is bipartite: colour $A_i$ with $0$, centres with $1$, position $s$ with $s\bmod2$, and layer $k$ with $k\bmod2$. For target gadgets add $h$ to the colours. So all walks between two fixed vertices have lengths of the same parity.

\paragraph{(b) The middle.} Give every source gadget the height $0$, every target gadget the height $h$ and layer $k$ the height $k$. Heights of adjacent vertices differ by at most $1$. So a walk from layer $0$ to layer $h$ has at least $h$ edges. If it has exactly $h$, it goes up one layer in each step and uses only edges of lines.

\paragraph{(c) The line is the only short route.} Consider the graph up to level $(t,i,j)$. Let $s$ be a vertex of layer $0$ attached to position $Q_t$ of source gadget $i$, and $e$ a vertex of layer $h$ attached to position $Q_t$ of target gadget $j$. We show that every walk with $h$ edges from $s$ to $e$ is $\Lambda(t,i,j)$. By the order of the levels, $s=(0,b(i,j'))$ with $j'\le j$, and $e=(h,b(i',j)+ht)$ with $i'\le i$. The positions differ by
\[ht+b(i',j)-b(i,j')=ht+g(i-i')+(j-j')\ge ht,\]
with equality only for $i'=i$ and $j'=j$. By (b) such a walk consists of $h$ edges of lines, and all slopes present are at most $t$. So equality holds, every edge has slope $t$, and the walk is $\Lambda(t,i,j)$.

\paragraph{(d) The ends.} Let $x\in A_i$, $y\in D_j$ and $\delta=Q_t-P_t$. Take a walk from $x$ to $y$ in the graph up to level $(t,i,j)$. Its first edge that leaves source gadget $i$ starts at some position $Q_u$; let $c_i^v$ be the last centre before it. Here $u,v\le t$, since later attachments and centre edges are not present yet. After $c_i^v$ the walk stays on the path of the gadget, since a vertex of $A_i$ is left only through a centre. If the walk needs $r$ edges from $x$ to this last visit of $c_i^v$, then the part up to and including the attachment edge has length at least
\[r+1+(Q_u-P_v)+1=r+2+\delta+2(t-u)+2(t-v).\]
Here $r\ge1$, and $r$ is odd by (a). So the length is at least $\delta+3$. It is at least $\delta+5$ if the walk does not use the edge $xc_i^t$, because then $v<t$ or $r\ge3$. It is larger by a further $2$ if $u<t$. The same holds for the part from the last edge that enters target gadget $j$. Between the two parts the walk leads from layer $0$ to layer $h$. Therefore $d(x,y)=2(\delta+3)+h$ at level $(t,i,j)$, attained through $c_i^t$, $\Lambda(t,i,j)$ and $e_j^t$.

\begin{lemma}\label{lem:six}
Let $H$ be hierarchical $\beta$-additive with $\beta<6$. For all $t,i,j$, the set $H$ contains all $F$ edges between $c_i^t$ and $A_i$, or all $F$ edges between $e_j^t$ and $D_j$, or the line $\Lambda(t,i,j)$.
\end{lemma}

\begin{proof}
Otherwise there are $x\in A_i$ and $y\in D_j$ such that $H$ misses $xc_i^t$, $ye_j^t$ and an edge of the line. Take a walk from $x$ to $y$ in $H$ at level $(t,i,j)$, if there is one. By (d) each of its two ends costs at least $2$ more than in the graph. If one of them uses an attachment of an earlier phase, it costs another $2$, and the middle has at least $h$ edges. Otherwise the middle, from the first exit from source gadget $i$ to the last entry into target gadget $j$, is a walk between two vertices as in (c) that is not the line, so it has more than $h$ edges, and by (a) at least $h+2$. In both cases the error is at least $6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
Fix $t$. If at most $g/2$ of the centres $c_i^t$, or at most $g/2$ of the centres $e_j^t$, miss an edge to their set, then $H$ has at least $gF/2$ edges at centres of phase $t$. Otherwise Lemma~\ref{lem:six} shows that $H$ contains more than $g^2/4$ lines of phase $t$, which are edge-disjoint. Hence
\[\abs H\ge T\cdot\min(gF/2,\;g^2h/4).\]
The graph has $2g(F+5T-2)+(h+1)(g^2+hT)$ vertices. For an integer $q\ge1$ take $h=q$, $g=q^2$ and $T=F=q^3$. This gives $14q^5+2q^4-4q^2\le16q^5$ vertices and $\abs H\ge q^8/4$. For other $n\ge16$ take the largest $q$ with $16q^5\le n$ and add isolated vertices.
\end{proof}

\section{Larger error}\label{sec:upper}

We prove Theorem~\ref{thm:upper}.

\subsection*{Tools}

We use the following from~\cite{hs}. For an integer parameter $\Delta$, the clustering of \cite[Section~5]{hs} gives a set $H_C$ of $O(n\Delta)$ edges and at most $n/\Delta$ disjoint clusters \cite[Lemma~7]{hs}. A cluster is a set of vertices with a centre, a star that joins the centre to its other vertices, and a first level from which the star is present in $H_C$. If an edge of $G_\ell$ is not in $H_C$, then one of its ends lies in a cluster whose star is present at level $\ell$ \cite[Lemma~8]{hs}. Let $S$ be the set of centres. A hierarchical $\beta'$-additive spanner for the pairs $S\times S$, together with $H_C$ and $O(n^2/\Delta)$ further edges, is a hierarchical $(\beta'+4)$-additive spanner for all pairs \cite[Theorem~9]{hs}.

\begin{lemma}[path buying over levels]\label{lem:buy}
Let $U,U'\subseteq V$ and $X\ge1$. There is a set $H\supseteq H_C$ with at most $6(\abs U+\abs{U'})(n/\Delta)(X+1)$ edges outside $H_C$ such that $d(u,v,H_\ell)\le d(u,v,G_\ell)+2$ for all $\ell$, $u\in U$ and $v\in U'$ with $d(u,v,G_\ell)\le X$.
\end{lemma}

\begin{proof}
Start with $H=H_C$. For $\ell=1,\dots,L$, and for each such pair $(u,v)$ in turn, check whether the current error at level $\ell$ is larger than $2$. If so, add a shortest path $\pi$ of $G_\ell$ from $u$ to $v$. Let $y$ be the number of clusters that meet $\pi$ and have their star in $G_\ell$. Every edge of $\pi$ outside $H_C$ has an end in one of them. A cluster with its star in $G_\ell$ has at most $3$ vertices on $\pi$, since $\pi$ is a shortest path, and a vertex lies on at most $2$ edges of $\pi$. So at most $6y$ edges are added.

Let $K$ be one of these clusters and $w$ a vertex of $K$ on $\pi$. Suppose that, before the step, the distance from $u$ to $K$ in $H_\ell$ was at most $d(u,w,\pi)$ and the distance from $K$ to $v$ at most $d(w,v,\pi)$. Then the star of $K$ would give $d(u,v,H_\ell)\le d(u,v,G_\ell)+2$. So at least one of these two distances drops in the step, to a value of at most $X$. Such a distance, from a vertex of $U$ or $U'$ to a cluster in the current graph $H_\ell$, never increases, because $H$ grows and so does $\ell$. So it can drop to a value in $[0,X]$ at most $X+1$ times. There are at most $(\abs U+\abs{U'})(n/\Delta)$ such distances. Each step adds at most $6y$ edges and causes at least $y$ drops, which gives the bound.
\end{proof}

\subsection*{Construction}

Let $k\ge2$ be constant, $\Delta=\ceil{n^{(k+1)/(2k+1)}}$ and $X_i=n^{(k+1+i)/(2k+1)}$ for $1\le i\le k-1$. For $n$ large enough we have $X_{i+1}\ge2X_i$ and $X_1\ge4$; smaller $n$ are covered by the constant in the bound. Empty levels can be dropped, so $L\le n^2$. For all $c,c'\in S$ and all $\ell$ fix a shortest path $\sigma$ of $G_\ell$ from $c$ to $c'$, if there is one. Let $R_0=S$. For $1\le i<k$ let $R_i$ be a set of $O(n\log n/X_i)$ vertices that hits, on every such path $\sigma$ of length more than $X_i$, the vertices at positions in $[X_i/4,X_i/2)$ counted from either end \cite[Lemma~4]{hs}. The set $H$ consists of
\begin{itemize}
\item $H_C$ and the $O(n^2/\Delta)$ edges of \cite[Theorem~9]{hs},
\item the sets of Lemma~\ref{lem:buy} for $U=R_{i-1}$, $U'=R_{i-1}\cup R_i$ and $X=X_i$, for $1\le i<k$,
\item the hierarchical preserver of \cite[Theorem~5]{hs} for the pairs $R_{k-1}\times R_{k-1}$.
\end{itemize}

\paragraph{Size.} The set $H_C$ and the edges of \cite[Theorem~9]{hs} have $O(n\Delta+n^2/\Delta)=O(n\Delta)$ edges. Lemma~\ref{lem:buy} adds $O((\abs{R_{i-1}}+\abs{R_i})(n/\Delta)X_i)$ edges. For $i=1$ the set $S$ gives $(n/\Delta)^2X_1\le n^{(3k+2)/(2k+1)}\le n\Delta$. For $i\ge2$ the set $R_{i-1}$ gives $O(n^2\log n\cdot X_i/(X_{i-1}\Delta))=O(n\Delta\log n)$, as $X_i/X_{i-1}=n^{1/(2k+1)}$. The set $R_i$ gives $O(n^2\log n/\Delta)$, which is smaller. The preserver has $O(n\sqrt{\abs{R_{k-1}}\,n\log n})=O(n^2\log n/\sqrt{X_{k-1}})$ edges, and $X_{k-1}=n^{2k/(2k+1)}$, so this is $O(n^{(3k+2)/(2k+1)}\log n)$. The total is $O(n^{1+(k+1)/(2k+1)}\log n)$.

\paragraph{Error.} Let $c,c'\in S$ be connected in $G_\ell$, let $\sigma$ be their fixed path and $\abs\sigma$ its length. Let $t$ be the least $i<k$ with $\abs\sigma\le X_i$, or $t=k$ if there is none. Put $r_0=c$, and for $1\le i<t$ let $r_i\in R_i$ be on $\sigma$ at a position in $[X_i/4,X_i/2)$ from $c$. Define $r'_i$ in the same way from $c'$. Since $X_i\ge2X_{i-1}$ and $\abs\sigma>X_i$ for $i<t$, the vertices $r_0,\dots,r_{t-1},r'_{t-1},\dots,r'_0$ appear on $\sigma$ in this order. The segments from $r_{i-1}$ to $r_i$ and from $r'_i$ to $r'_{i-1}$, for $i<t$, are shortest paths of length at most $X_i$, so Lemma~\ref{lem:buy} gives error at most $2$ for each. For $t<k$ the middle segment from $r_{t-1}$ to $r'_{t-1}$ has length at most $X_t$ and both ends in $R_{t-1}$, so its error is at most $2$ as well, and the sum is at most $4(t-1)+2\le4(k-1)$. For $t=k$ the middle segment is preserved exactly, and the sum is at most $4(k-1)$. By \cite[Theorem~9]{hs} the error for all pairs is at most $4(k-1)+4=4k$.\qed

\section{Numerical checks}

The following scripts test the constructions on small cases. They are in the folder \path{laif/hierarchical-additive-spanners/sim} of \url{https://github.com/ssenge/LAIF}. They do not test the asymptotic exponents.
\begin{itemize}
\item \path{check_quadratic.py}: the graphs of Section~\ref{sec:quad}, and variants with spacing $1$ and $3$ between the attachments. For spacing $2$ it checks, for all patterns of the edges at one vertex of $A$ and one of $D$ and $L\le5$, that two missing edges at a level give error at least $4$. It also checks that the double stars have error $4$ over all pairs and levels, and that greedy minimal spanners of small graphs for random edge orders have at least $ML$ edges in $A\times B$ and $C\times D$.
\item \path{check_depth.py}: six graphs of Section~\ref{sec:depth} with $p,L\le3$ and $M\le2$. For every row, column, level and pair of end vertices, removing only the two corresponding edges gives error at least $4$.
\item \path{check_error4.py}: the graphs of Section~\ref{sec:six} for several parameters with $h\le4$, $g\le9$ and $T\le27$. It checks the number of vertices, that the levels are disjoint, the distance $d(x,y)$ of (d), and that the error is at least $6$ when the edges $xc_i^t$ and $ye_j^t$ and any one edge of the line are missing, for one random pair $x,y$ per tested level. The small graphs are tested at all levels, the larger ones at random levels.
\item \path{check_upper.py}: the construction of Section~\ref{sec:upper} with small artificial parameters, and with a simpler preserver, on random and structured graphs. It checks the size bound of Lemma~\ref{lem:buy}, the error of the segments, and the error for all pairs at all levels, which stays far below $4k$ on these graphs. The total size is not checked.
\end{itemize}

\section{Scope}

The theorems are proved on paper and are not formalized in Lean.
\begin{itemize}
\item For $4\le\beta<6$ the bounds $\Omega(n^{8/5})$ and $\Ot(n^{5/3})$ do not meet. The graphs of Theorem~\ref{thm:six} have depth $\Theta(n^{7/5})$. For constant $\beta\ge6$ the lower bound is $\Omega(n^{3/2})$ from~\cite{hs}, and for $6\le\beta<8$ the upper bound is that of~\cite{hs} as well.
\item For $\beta=4k$ with constant $k\ge2$ the upper exponent $1+(k+1)/(2k+1)$ stays above the lower exponent $3/2$.
\item In Theorem~\ref{thm:depth} the upper bound needs $\beta\ge2$. The lower bound holds for smaller $\beta$ as well.
\item The upper bound of Theorem~\ref{thm:depth} uses the clustering of~\cite{hs}. Theorem~\ref{thm:upper} also uses its hitting sets and its subset preserver.
\end{itemize}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}